\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\dis}{\operatorname{dis}}
\newcommand{\bl}{\operatorname{bl}}
\newcommand{\SB}{\widetilde{S}^B_n}
\newcommand{\SC}{\widetilde{S}^C_n}
\newcommand{\cost}{\$}
\newcommand{\tr}[2]{\langle(#1\ \,#2)\rangle}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\title{The cost of elements in affine type B}
\hypersetup{pdftitle={The cost of elements in affine type B},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 26 December 2026}
\maketitle
\begin{abstract}
Lewis and Tenner defined a cost for the reflections of the classical finite and affine Weyl groups, where these groups act on the integers: the cost of a reflection is half of its total displacement. The cost of an arbitrary element is the smallest total cost of a factorization into reflections. They found simple formulas for this cost in the finite types and in the affine types A and C, and they conjectured a formula for affine type B. We prove this conjecture. The proof is elementary, and it is formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $n\ge1$ and $N=2n+2$. An \emph{affine signed permutation} is a bijection $w:\Z\to\Z$ with $w(-i)=-w(i)$ and $w(i+N)=w(i)+N$ for all $i$. These bijections form the group $\SC$, a Coxeter group of affine type~C \cite{ee}. It follows that $w(N-i)=N-w(i)$ and that $w$ fixes all multiples of $n+1$. The subgroup
\[
\SB=\{w\in\SC:\ \#\{i>0:w(i)<0\}\text{ is even}\}
\]
is a Coxeter group of affine type~B. The \emph{total displacement} of $w$ is $\dis(w)=\sum_{i=1}^n|w(i)-i|$.

Two integers are in the same class if they are congruent modulo $N$ up to sign. Let $x\ne y$, and suppose that some element of the group exchanges $x$ and $y$. The \emph{transposition} $\tr xy$ is the element that exchanges $x$ and $y$ and fixes all integers outside the classes of $x$ and $y$. The transpositions are the reflections of the Coxeter group. In $\SB$ they are the elements $\tr xy$ where $x$ and $y$ are in different classes and are not multiples of $n+1$, and the elements $\tr xy$ where $x+y$ is an odd multiple of $N$ and $x$ is not a multiple of $n+1$. We have $\dis(\tr xy)=2|x-y|$ in the first case and $\dis(\tr xy)=|x-y|$ in the second case.

Lewis and Tenner~\cite{lt} defined the cost of a transposition as $\cost(t)=\dis(t)/2$ and the cost of an element $w$ as
\[
\cost(w)=\min\{\cost(t_1)+\dots+\cost(t_k):\ w=t_1\cdots t_k\text{ with transpositions }t_1,\dots,t_k\}.
\]
This is a variant of the depth of Petersen and Tenner~\cite{pt}, which was studied in the finite types B and D by Bagno, Biagioli, Novick, and Woo~\cite{bbnw}. In the finite type A, the finite type B, and the affine types A and C, Lewis and Tenner proved $\cost(w)=\dis(w)/2$. For the finite type D they proved a formula with a correction term. For affine type~B they stated a conjecture, as follows.

Let $[j]=\{1,\dots,j\}$ and $\pm[j]=\{\pm1,\dots,\pm j\}$. For $w\in\SC$, an integer $j\in[n-1]$ is \emph{good} if $w$ maps $\pm[j]$ to itself. It is \emph{very good} if, in addition, $\#\{i\in[j]:w(i)<0\}$ is even. Let $\bl^C(w)$ be $1$ plus the number of good integers, and let $\bl^B(w)$ be $1$ plus the number of very good integers. (In~\cite{lt} these numbers are written with $\widetilde C$ and $\widetilde B$.)

\begin{theorem}\label{thm:main}
For all $w\in\SB$,
\[
\cost(w)=\tfrac12\dis(w)+\bl^C(w)-\bl^B(w).
\]
\end{theorem}

This is Conjecture~4.2 of~\cite{lt}. For example, let $n=2$ and $w(1)=-1$, $w(2)=-2$. Then $\dis(w)=6$. The integer $1$ is good but not very good, so $\cost(w)=4$. A factorization with this cost is $w=\tr12\,\tr1{{-2}}$, with the costs $1$ and $3$.

\begin{corollary}\label{cor}
For all $w\in\SB$ we have $0\le\cost(w)-\frac12\dis(w)\le n-1$.
\end{corollary}

Lewis and Tenner also have a conjecture and a question about affine type~D \cite[Conjecture~4.3 and Question~4.4]{lt}. We do not treat them here. A later paper of the same authors~\cite{lt2} studies when $\frac12\dis(w)$ is equal to the Coxeter length, in the finite types A and B and in the affine types A and C. We found no earlier proof of the conjecture.

\paragraph{Idea of the proof.} We say that $j\in[n-1]$ is \emph{bad} for $w$ if it is good but not very good, and we write $b(w)$ for the number of bad integers. Let
\[
\varphi(w)=\tfrac12\dis(w)+b(w).
\]
Theorem~\ref{thm:main} says that $\cost(w)=\varphi(w)$. Section~\ref{sec:low} shows that the multiplication by a transposition $t$ increases $\varphi$ by at most $\cost(t)$. Section~\ref{sec:up} gives, for each $w\ne1$, a transposition $t$ such that $\varphi(wt)\le\varphi(w)-\cost(t)$.

\section{The lower bound}\label{sec:low}
We use the following remark from~\cite{lt}: if $i$ and $k$ are in the same class, then $|w(i)-i|=|w(k)-k|$. So in the definition of $\dis(w)$ we can replace $[n]$ by any set with one element from each class that does not consist of multiples of $n+1$. In particular, we can use the set $\{t(1),\dots,t(n)\}$ for every $t\in\SC$.

\begin{lemma}\label{lem:new}
Let $w\in\SC$, let $t\in\SB$ be a transposition, and let $u=wt$. If $j$ is bad for $u$ and not bad for $w$, then there is $i\in[j]$ with $|u(i)|\le j<|t(i)|$.
\end{lemma}
\begin{proof}
Since $j$ is good for $u$, we have $|u(i)|\le j$ for all $i\in[j]$. Suppose that $|t(i)|\le j$ for all $i\in[j]$. Then $t$ maps $\pm[j]$ to itself, and so does $w=ut^{-1}$. So $j$ is good for $w$. If $t(i)=i$ for all $i\in[j]$, then $u$ and $w$ are equal on $[j]$, and $j$ is bad for $w$, a contradiction. Otherwise $t(i)=k\ne i$ for some $i\in[j]$ and $k\in\pm[j]$, and $t=\tr ik$. If $k=-i$, then $i$ is the only positive integer with a negative image under $t$, and $t\notin\SB$. So $k\ne-i$, and $t$ exchanges $i$ and $k$, and fixes the other elements of $[j]$ except $|k|$. If $k>0$, then $u$ takes the values $w(k),w(i)$ at the places $i,k$. If $k<0$, then $u$ takes the values $-w(|k|),-w(i)$ at the places $i,|k|$. In both cases, the numbers of negative values of $u$ and of $w$ on $[j]$ have the same parity. So $j$ is bad for $w$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:low}
Let $w\in\SC$, and let $t\in\SB$ be a transposition. Then $\varphi(wt)\le\varphi(w)+\cost(t)$.
\end{proposition}
\begin{proof}
Let $u=wt$, and for $i\in[n]$ let $\varepsilon_i=\max\bigl(0,\ |t(i)|-\max(i,|u(i)|)\bigr)$. By Lemma~\ref{lem:new}, each $j$ that is bad for $u$ and not for $w$ satisfies $\max(i,|u(i)|)\le j<|t(i)|$ for some $i\in[n]$. For a fixed $i$ there are at most $\varepsilon_i$ such $j$. So $b(u)-b(w)\le\sum_i\varepsilon_i$.

For all integers $p,q,r$ we have
\[
|r-p|+|q-r|-|q-p|\ \ge\ 2\max\bigl(0,\ |r|-\max(|p|,|q|)\bigr).
\]
To see this, we may assume $r>\max(|p|,|q|)$, because the left side is not negative and does not change if we change all three signs. Then the left side is $2r-p-q-|q-p|=2(r-\max(p,q))$, and $\max(p,q)\le\max(|p|,|q|)$. We use this with $p=i$, $q=u(i)=w(t(i))$, and $r=t(i)$, and we take the sum over $i\in[n]$. By the remark before Lemma~\ref{lem:new}, $\sum_i|w(t(i))-t(i)|=\dis(w)$. We get
\[
\dis(t)+\dis(w)-\dis(u)\ge2\sum_i\varepsilon_i\ge2\bigl(b(u)-b(w)\bigr),
\]
and this is the statement.
\end{proof}

The identity has $\varphi(1)=0$. By induction, $\varphi(t_1\cdots t_k)\le\cost(t_1)+\dots+\cost(t_k)$ for all transpositions $t_1,\dots,t_k\in\SB$. So $\cost(w)\ge\varphi(w)$ for all $w\in\SB$.

\section{The upper bound}\label{sec:up}
\begin{proposition}\label{prop:up}
Let $w\in\SB$ and $w\ne1$. Then there is a transposition $t\in\SB$ with $\varphi(wt)\le\varphi(w)-\cost(t)$.
\end{proposition}
All values of $\varphi$ are nonnegative multiples of $\frac12$, and $\cost(t)>0$. So we can apply Proposition~\ref{prop:up} again and again until we reach the identity. Then $wt_1\cdots t_k=1$ and $\varphi(w)\ge\cost(t_1)+\dots+\cost(t_k)$. Since $w=t_k\cdots t_1$, we get $\cost(w)\le\varphi(w)$, and Theorem~\ref{thm:main} follows. Corollary~\ref{cor} follows because $0\le b(w)\le n-1$.

In the rest of this section we prove Proposition~\ref{prop:up}. We use the following transpositions of $\SB$, with $a,b\in[n]$ and $a<b$:
\[
\tr ab,\qquad \tr a{{-b}},\qquad \tr a{{N-a}},\qquad \tr a{{-N-a}} .
\]
We always write $u=wt$. We need three facts.

\begin{enumerate}
\item[(F1)] \emph{Let $t=\tr xy$ with $x<y$, $w(x)\ge y$, and $w(y)\le x$. Then $\frac12\dis(wt)=\frac12\dis(w)-\cost(t)$.} Indeed, the move of $w(x)$ from $x$ to $y$ and the move of $w(y)$ from $y$ to $x$ make both displacements smaller by $y-x$. If $x$ and $y$ are in the same class, then only one of them is counted. In this situation we call $(x,y)$ a \emph{descent pair}.
\item[(F2)] \emph{Suppose that $j$ is bad for $wt$ and not for $w$. If $t=\tr a{{\pm b}}$ with $a<b$ in $[n]$, then $a\le j<b$ and $|w(b)|\le j$. If $t=\tr ay$ with $a\in[n]$ and $y\in\{N-a,-N-a\}$, then $a\le j$ and $|w(y)|\le j$.} This is Lemma~\ref{lem:new}, because $t$ moves only $a$ and $b$, or only $a$, in $[n]$, and $|t(b)|=a<b$ in the first case.
\item[(F3)] \emph{If $j\in[n]$ is such that $w$ does not map $\pm[j]$ to itself, then $|w(x)|>j$ for some $x\in[j]$.} This is clear because $w$ is injective.
\end{enumerate}
We call $x$ a \emph{negative place} if $x>0$ and $w(x)<0$. The number of negative places is even. If $z>n$ is a negative place, then we can write $z=kN+r$ or $z=kN-r$ with $r\in[n]$ and $k\ge1$, and we get
\begin{equation}\label{eq:far}
w(r)<-kN\quad\text{or}\quad w(r)>kN,
\end{equation}
respectively. By (F1) and (F2), if $(x,y)$ is a descent pair and no new bad integer appears, then $t=\tr xy$ satisfies Proposition~\ref{prop:up}.

\subsection*{Case A: there is a bad integer}
Let $j_0$ be bad for $w$. The number of negative places in $[j_0]$ is odd, so there is a negative place larger than $j_0$.

\emph{Case A1: there is a negative place in $\{j_0+1,\dots,n\}$.} Let $y$ be the smallest one. The number of negative places in $[y-1]$ is odd.

Suppose that $y-1$ is bad. Then $|w(y)|\ge y$, and there is $a\in[y-1]$ with $w(a)=\pm(y-1)$. If $w(a)=y-1$, let $t=\tr ay$. Then $u(a)=w(y)$ and $u(y)=y-1$, and
\[
\dis(w)-\dis(wt)=(y-1-a)+(y+|w(y)|)-(a+|w(y)|)-1=2(y-a)-2=2\cost(t)-2 .
\]
If $w(a)=-(y-1)$, let $t=\tr a{{-y}}$. Then $u(a)=|w(y)|$ and $u(y)=y-1$, and
\[
\dis(w)-\dis(wt)=(y-1+a)+(y+|w(y)|)-(|w(y)|-a)-1=2(y+a)-2=2\cost(t)-2 .
\]
In both cases $|w(y)|\ge y$ and (F2) show that no new bad integer appears. But $y-1$ is not good for $u$, because $|u(a)|=|w(y)|\ge y$. So $b(wt)\le b(w)-1$, and $\varphi(wt)\le\varphi(w)-\cost(t)$.

Suppose that $y-1$ is not bad. Then it is not good. By (F3) there is $x\in[y-1]$ with $|w(x)|\ge y$. We have $x>j_0$ because $j_0$ is good, so $w(x)>0$ by the choice of $y$. Hence $(x,y)$ is a descent pair. Let $t=\tr xy$. If $x\le j<y$, then $[j]$ contains, for $u$, an odd number of negative places in $[j_0]$ and the additional negative place $x$, and no others. So $j$ is not bad for $u$.

\emph{Case A2: there is no negative place in $\{j_0+1,\dots,n\}$.} Then there is a negative place $z>n$. We use~\eqref{eq:far}. We have $r>j_0$, because $j_0$ is good, and then $w(r)>0$. So $w(r)>N$. Hence $(r,N-r)$ is a descent pair, because $w(N-r)=N-w(r)<0$. Let $t=\tr r{{N-r}}$. For $j\ge r$ with $j<n$, the negative places of $u$ in $[j]$ are those of $w$ in $[j_0]$ and the place $r$. Their number is even, and $j$ is not bad for $u$.

\subsection*{Case B: there is no bad integer, and at least two negative places in $[n]$}
Let $a<b$ be the two smallest negative places, and let $A=|w(a)|$ and $B=|w(b)|$.

\emph{Case B1: $B<a$ and $B<A$.} The set $\pm[a-1]$ is not mapped to itself, because it contains $w(b)$. By (F3) there is $x<a$ in $[n]$ with $|w(x)|\ge a$, and $w(x)>0$. So $(x,a)$ is a descent pair. Let $t=\tr xa$. If $j$ is a new bad integer, then $x\le j<a$ and $A\le j$ by (F2). But $u(b)=w(b)=-B$, and $B<A\le j<b$, so $j$ is not good for $u$, a contradiction.

\emph{Case B2: $b\le A$, and not Case B1.} Then $a\le B$, because otherwise $B<a<b\le A$. So $w(-b)=B\ge a$ and $w(a)=-A\le-b$, and $(-b,a)$ is a descent pair. Let $t=\tr a{{-b}}$. For $a\le j<b$, there is no negative place of $u$ in $[j]$, because $u(a)=B$. So there is no new bad integer.

\emph{Case B3: $A<b$, and not Case B1.} There is one negative place in $[b-1]$, and $b-1$ is not bad, so it is not good. By (F3) there is $x\in[b-1]$ with $|w(x)|\ge b$. Since $A<b$, we have $x\ne a$, so $w(x)>0$, and $(x,b)$ is a descent pair. Let $t=\tr xb$. If $j$ is a new bad integer, then $x\le j<b$ and $B\le j$. If $a\le j$, then $u$ has exactly the two negative places $a$ and $x$ in $[j]$, a contradiction. So $j<a$, and $B<a$. Since we are not in Case B1, $A\le B\le j$. But $u(a)=w(a)=-A$ and $a>j$, so $j$ is not good for $u$, a contradiction.

\subsection*{Case C: there is no bad integer, and exactly one negative place $a$ in $[n]$}
Let $A=|w(a)|$.

\emph{Case C1: $w(i)>N$ for some $i\in[n]$.} Then $i\ne a$. Let $v=w(i)-N>0$, so that $w(N-i)=-v$.

Suppose first that $v<a$ and $v<A$. Then $\pm[a-1]$ is not mapped to itself, because it contains $w(N-i)$. As in Case B1, there is $x<a$ with $w(x)\ge a$, and $(x,a)$ is a descent pair. Let $t=\tr xa$. If $j$ is a new bad integer, then $x\le j<a$ and $A\le j$. The value $-v$ is in $\pm[j]$. We have $u(z)=-v$ for $z=t(N-i)=N-t(i)$, and $z>n$ because $t(i)\in[n]$. So $j$ is not good for $u$, a contradiction.

Suppose now that $v\ge a$ or $v\ge A$. Let $t=\tr i{{N-i}}$. Since $w(i)>N$, $(i,N-i)$ is a descent pair. If $j$ is a new bad integer, then $i\le j$ and $v\le j$. We have $u(i)=-v$. If $a\le j$, then $u$ has exactly the two negative places $a$ and $i$ in $[j]$, a contradiction. So $v\le j<a$, and hence $A\le v\le j$. But $u(a)=w(a)=-A$ and $a>j$, a contradiction.

\emph{Case C2: $w(i)\le N$ for all $i\in[n]$.} The number of negative places is even, so there is another negative place $z>n$. By~\eqref{eq:far}, $w(r)<-N$ for some $r\in[n]$, and $r=a$. So $A>N$. If there is $x<a$ in $[n]$ with $w(x)\ge a$, then $(x,a)$ is a descent pair, and there is no new bad integer for $t=\tr xa$ because $|w(a)|>n$. If there is no such $x$, then $\pm[a-1]$ is mapped to itself. Since $w(a+N)=N-A$ and $a+N\notin\pm[a-1]$, we get $A-N\ge a$. So $w(-N-a)=A-N\ge a$ and $w(a)=-A\le-N-a$, and $(-N-a,a)$ is a descent pair. Let $t=\tr a{{-N-a}}$. Then $u(a)=A-N>0$, so $u$ has no negative place in $[n]$, and there is no new bad integer.

\subsection*{Case D: there is no negative place in $[n]$}
Then there is also no bad integer.

\emph{Case D1: $w(i)>N$ for some $i\in[n]$.} We choose $i$ such that $w(i)$ is as large as possible. Let $v=w(i)-N$ and $t=\tr i{{N-i}}$. Again $(i,N-i)$ is a descent pair. Let $j$ be a new bad integer. Then $i\le j$ and $v\le j$. The place $N-i$ is negative for $w$, so there is a second negative place $z\ne N-i$, and $z>n$. By~\eqref{eq:far} there are $r\in[n]$ and $k\ge1$ with $z=kN-r$ and $w(r)>kN$. If $r=i$, then $k\ge2$ and $v>N$, which contradicts $v\le j$. So $r\ne i$, and $N<w(r)<w(i)$. Then $u(N-r)=w(N-r)=-(w(r)-N)$ is in $\pm[j]$, but $N-r>j$. So $j$ is not good for $u$, a contradiction.

\emph{Case D2: $w(i)\le N$ for all $i\in[n]$, and $w(a)\ge N-a$ for some $a\in[n]$.} Then $w(a)<N$, because $w(N)=N$, and $w(N-a)=N-w(a)\le a$, so $(a,N-a)$ is a descent pair. For $t=\tr a{{N-a}}$ we have $u(a)=N-w(a)>0$. So $u$ has no negative place in $[n]$, and there is no bad integer for $u$.

\emph{Case D3: $0<w(i)<N-i$ for all $i\in[n]$.} We show that there is a descent pair $(a,b)$ with $a,b\in[n]$. Then $u$ has no negative place in $[n]$ for $t=\tr ab$, and we are done.

Suppose that $w(a)>n$ for some $a\in[n]$. If there is $b$ with $a<b\le n$ and $w(b)\le a$, then $(a,b)$ is a descent pair. Otherwise $a<w(b)<N-a$ for all $b$ with $a\le b\le n$. By the symmetry $w(N-b)=N-w(b)$, the same is true for all $b$ with $a\le b<N-a$. So $w$ maps a set with $N-2a$ elements injectively to a set with $N-2a-1$ elements, which is impossible.

Suppose that $w(i)\le n$ for all $i\in[n]$. Then $w$ is a permutation of $[n]$, and it is not the identity. Let $p$ be the smallest place with $w(p)\ne p$, and let $w(q)=p$. Then $p<q$. The set $\pm[q-1]$ is not mapped to itself, because it contains $w(q)$. By (F3) there is $x<q$ in $[n]$ with $w(x)\ge q$, and $x\ge p$ because the smaller places are fixed. So $w(q)=p\le x$, and $(x,q)$ is a descent pair. This completes the proof of Proposition~\ref{prop:up} and of Theorem~\ref{thm:main}.

\section{The formal proof}\label{sec:lean}
\begin{sloppypar}\raggedright
Theorem~\ref{thm:main} is formalized in Lean~4. The files are in the commit \texttt{b5f3f999763ab5}\allowbreak\texttt{31c0e17a352edd}\allowbreak\texttt{dc654d74e01d} of the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. The main definitions and the main statement are as follows, with some symbols written in ASCII.
\end{sloppypar}
{\small
\begin{verbatim}
structure InC (n : Nat) (w : Equiv.Perm Int) : Prop where
  odd : forall i, w (-i) = -w i
  shift : forall i, w (i + (2 * n + 2)) = w i + (2 * n + 2)

def InB (n : Nat) (w : Equiv.Perm Int) : Prop :=
  InC n w /\ Even {i : Int | 0 < i /\ w i < 0}.ncard

def Cl (n : Nat) (x y : Int) : Prop :=
  (2 * n + 2 : Int) | x - y \/ (2 * n + 2 : Int) | x + y

def IsTransp (n : Nat) (t : Equiv.Perm Int) : Prop :=
  InB n t /\ exists x y : Int, x != y /\ t x = y /\ t y = x /\
    forall i, Not (Cl n i x) -> Not (Cl n i y) -> t i = i

theorem Bargain.affine_B_cost (hw : InB n w) :
    IsLeast {c : Rat | exists l : List (Equiv.Perm Int),
        (forall t in l, IsTransp n t) /\ l.prod = w /\ cost n l = c}
      ((dis n w : Rat) / 2 + blC n w - blB n w)
\end{verbatim}
}
\begin{sloppypar}
Here \texttt{cost n l} is the sum of $\dis(t)/2$ over the list \texttt{l}, and \texttt{blC} and \texttt{blB} are defined as in the introduction. The statement includes that the minimum exists, and in particular that the transpositions generate the group. In Lean, \texttt{phi} is $2\varphi$. Lemma~\ref{lem:new} is \texttt{newbad}, which gives the possible places $i$ explicitly, Proposition~\ref{prop:low} is \texttt{phi\_mul}, and the lower bound is \texttt{lower}. The fact~(F1) is \texttt{full}, (F2) is \texttt{nb1}, \texttt{nb2}, and \texttt{nb3}, (F3) is \texttt{exists\_out}, and~\eqref{eq:far} is \texttt{rep\_neg}. Case~A is \texttt{caseA}, Case~B is \texttt{caseB2}, Case~C is \texttt{caseB1}, Case~D is \texttt{caseB0}, Proposition~\ref{prop:up} is \texttt{step}, and the upper bound is \texttt{upper}. The upper bound of Corollary~\ref{cor} is \texttt{bl\_diff\_le}.
\end{sloppypar}

{\raggedright The proof is in the files \path{Proofs/BhBase.lean}, \path{Proofs/BhLow.lean}, \path{Proofs/BhStep.lean}, \path{Proofs/BhUp.lean}, and \path{Proofs/BhMain.lean}. The file \path{Proofs/Check/Bargain.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.\par}

We also computed the costs of all elements of cost at most $18$, $16$, $13$, $10$ for $n=2,3,4,5$ with Dijkstra's algorithm, and compared them with Theorem~\ref{thm:main} (17252 elements). We tested the choice of $t$ in Section~\ref{sec:up} with 60000 random elements for $n\le8$. We searched for earlier proofs on 26 December 2026 (the paper that cites~\cite{lt}, arXiv, Zenodo, GitHub, and the web) and found none.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic; Version~1 was reviewed with Gemini, Google) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}